\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Optimality and Rigidity of the MANOVA Law for Random Subframes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\begin{document}
\title[Optimality and rigidity of the MANOVA law]{Optimality and Rigidity of the MANOVA Law for Random Subframes}
\author{Luca Blanchi}
\date{December 27, 2026}
\subjclass[2020]{Primary 42C15; Secondary 60B20, 94A15}
\keywords{Random subframes, MANOVA law, erasures, minimum mean square error, tight frames}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}

\begin{abstract}
Suppose that each column of a frame is retained independently with probability $p$.
Under a total energy constraint, the MANOVA law gives a lower bound for
the mean square error and an upper bound for the Shannon transform
in every dimension. We show that either gap at a single positive
signal-to-noise ratio measures both the departure from tightness and
the concentration of the entries of the row projection. Near equality
at one density forces convergence to the MANOVA law at every density.
We follow the resolvent as $p$ varies. For unit norm tight frames this gives
a sharp linear bound on moment errors in terms of the average fourth coherence,
answering a question of Shmalo. In proportional dimensions the smallest
gaps under independent sampling have order $1/n$. For equiangular tight
frames we compute the leading corrections under both independent and
fixed-size sampling. The capacity bound and rigidity extend to independent
identically distributed powers with a finite logarithmic moment, provided
the power distribution is nonconstant.
\end{abstract}
\maketitle

\section{Random erasures}

Suppose that a receiver knows which columns of a signalling matrix are active.
With independent standard Gaussian inputs and noise, the error covariance
at signal-to-noise ratio $\rho$ is $(I+\rho F_S^*F_S)^{-1}$, where $S$ indexes
the active columns. How small can the average error be? How much of
the geometry of $F$ can one recover from near equality at a single $\rho$?

Let $F$ have $n$ columns in $\mathbb K^m$, with $\mathbb K=\R$ or
$\mathbb C$, $m<n$, and $\|F\|_F^2=n$. Include each column independently
with probability $p$, or sample $k$ columns uniformly and put $p=k/n$.
Write $\gamma=m/n$, $q=1-p$, $G=F^*F$, and $G_S=F_S^*F_S$. Set
\[
 M_\rho=\frac{\E\tr(I+\rho G_S)^{-1}}{np},\qquad
 C_\rho=\frac{\E\log\det(I+\rho G_S)}{np}.
\]
The denominators are deterministic in both models. Write $M_*,C_*$
for the integrals of $(1+\rho x)^{-1}$ and $\log(1+\rho x)$ against
the mean-one MANOVA law $\mu_{p,\gamma}$ at the \emph{current} ratios.
We specify the normalization below.

For a frame of full row rank let $P=F^*(FF^*)^{-1}F$. Define
\[
 \begin{aligned}
 E(P)&=\frac1n\sum_i(P_{ii}-\gamma)^2+
         \frac1n\sum_{i\ne j}|P_{ij}|^4,\\
 D(F)&=\frac1n\sum_{j=1}^m(\sqrt{\gamma\lambda_j(FF^*)}-1)^2+E(P).
 \end{aligned}
\]
The first term of $D$ measures the cost of making the frame tight
without changing its row space. For unit columns the diagonal term of
$E$ may be dropped up to a constant factor.

\begin{theorem}\label{main}
Under independent sampling, $M_\rho\ge M_*$ and $C_\rho\le C_*$
for $0<p<1$ and $0<\rho<\infty$, under the energy constraint alone.
For full row rank and either $\Delta=M_\rho-M_*$ or $\Delta=C_*-C_\rho$,
\begin{equation}\label{gap}
 cD(F)\le\Delta\le C D(F).
\end{equation}
The constants are uniform on compact subsets of
$0<p,\gamma<1$, $0<\rho<\infty$. In these ranges, under independent
sampling, the infimum of either gap among unit column frames is of order
$1/n$, even over $\R$.
For uniform sampling of $k$ columns and full row rank,
\[
 cD(F)-C'/n\le\Delta\le C D(F)+C'/n .
\]
\end{theorem}

For example, at $k=1$ the active Gram matrix of a unit column frame is
always $[1]$, so the Bernoulli lower bound for $M_\rho$ need not hold
at fixed size. No restriction $p<\gamma$ is needed for either estimate.

Haikin, Zamir and Gavish \cite{HZG,HZ} observed MANOVA spectra
in deterministic frames and identified the fourth-power term in
the fourth moment. Kunisky \cite[Theorem 1.9]{K} proved convergence
under an entrywise moment condition. Shmalo \cite[Theorems 1.1 and 1.3]{S}
characterized convergence for unit norm tight frames and, more generally,
asymptotic freeness from a random diagonal matrix. For projections his
criterion is exactly $E(P)\to0$. His proof estimates graph sums.
We obtain a quantitative bound from a single resolvent, including a
converse for frames with arbitrary singular values.

For a unit norm tight frame put $Z=\gamma F_S F_S^*$ and
$\varepsilon=n^{-1}\sum_{i\ne j}|\langle f_i,f_j\rangle|^4$.
Let $\nu_{p,\gamma}$ be the unscaled MANOVA law on the $m$-dimensional
space. Shmalo bounds the error in each moment by a constant times the
maximum coherence and asks whether one can use a power of $\varepsilon$
with exponent independent of the order \cite[Section 7, question 1]{S}.

\begin{theorem}\label{mom}
For independent sampling and every integer $r\ge1$,
\[
 \left|\frac1m\E\tr(Z-pI)^r-\int(x-p)^r\,d\nu_{p,\gamma}(x)\right|
 \le A^r p^2q^2\gamma^3\varepsilon
\]
with an absolute constant $A$. The exponent of $\varepsilon$ is optimal.
\end{theorem}

The optimization problems of Haikin, Gavish, Mixon and Zamir
\cite[Section 11]{H} include criteria that are singular at zero.
Jiang and Xu \cite[Theorem 1.1]{JX} determined the optimal asymptotic
log noise amplification and the spanning log determinant. Here the
regularization permits estimates uniform over all frames, including
those with singular subframes. For independent random powers, Theorem~\ref{powers} extends capacity
rigidity to any nonconstant law with finite logarithmic moment.
Proposition~\ref{powererror} shows why the corresponding error bound
requires care even for two positive power levels.
We return to log noise amplification
in Section~\ref{conseq}.

Jiang and Xu \cite[Theorem 1.1]{FM} found that the first expected
moment that can distinguish equiangular tight frames of equal size
is the sixth over $\mathbb C$ and the tenth over $\R$. See also
Shmalo \cite{SW} on the sixth moment. In Section~\ref{bias} we
sum the leading corrections of all orders. Doubled cycles retain
the squared phases, while doubled paths account for the difference
between independent and fixed-size sampling. Theorem~\ref{first}
gives the resulting bias at every positive signal-to-noise ratio.

\subsection{Normalizations}
Put $b_\pm=(\sqrt{q\gamma}\pm\sqrt{p(1-\gamma)})^2$.
The law $\sigma$ on selected coordinates before rescaling is
\[
 \frac{(p-\gamma)_+}{p}\delta_0+
 \frac{(p+\gamma-1)_+}{p}\delta_1+
 \frac{\sqrt{(b_+-x)(x-b_-)}}{2\pi p x(1-x)}
 \mathbf1_{(b_-,b_+)}(x)\,dx .
\]
Then $\mu_{p,\gamma}$ is the law of $x/\gamma$ for $x\sim\sigma$,
and $\nu_{p,\gamma}=(1-p/\gamma)\delta_0+(p/\gamma)\sigma$,
accounting for the change of dimension. For $L_*=\int(1+ux)^{-1}d\sigma(x)$,
\begin{equation}\label{quadratic}
 w(1+w)=-u(\gamma+w)(p+w),\qquad w=p(L_*-1),\quad w(0)=0.
\end{equation}
Indeed, with $u=-1/z$ the branch vanishing at infinity is
\[
 w=\frac{p+\gamma-z+\sqrt{(z-b_-)(z-b_+)}}{2(z-1)},
\]
where the square root is asymptotic to $z$. Stieltjes inversion of
$(1+w/p)/z$ gives the displayed density and the residues at zero
and one give the atoms. The identity holds near zero in $u$ and
along the positive real axis. In particular $M_*=L_*(\rho/\gamma)$.

\section{The energy constraint}

We first control the singular values without making any assumptions
on the row space. Throughout, $\lesssim$ allows constants as in
Theorem~\ref{main} unless stated otherwise.

\begin{lemma}\label{sv}
Under independent sampling $M_\rho\ge M_*$ and
\[
 \sum_j(\sqrt{\gamma\lambda_j(FF^*)}-1)^2
 \lesssim n(M_\rho-M_*).
\]
\end{lemma}

\begin{proof}
Put $B=\sqrt\rho F=[b_i]$, $W=(I+B_SB_S^*)^{-1}$ and $T=\E W$.
Subscripts $+i,-i$ force the $i$th bit to one or zero. Set
$u_i=W_{+i}b_i$, $y_i=b_i^*u_i$, $H=[\E u_i]$ and $y=n^{-1}\sum_i\E y_i$.
Then $0\le y_i<1$ and
\[
 pHB^*=I-T,\qquad t=\tr T/m=1-py/\gamma,\qquad M_\rho=1-y .
\]
For $g(v)=v(1-v)/(1-pv)$ the rank-one inverse formula gives
\[
 T=\E\left[W_{+i}+\frac{q u_i u_i^*}{1-y_i}\right]
 \succeq\E\frac{u_i u_i^*}{g(y_i)} .
\]
Here $W_{+i}\succeq u_i u_i^*/y_i$ by Cauchy--Schwarz, and zero
columns contribute zero. Testing against $T^{-1}\E u_i$ and applying
weighted Cauchy--Schwarz gives $(\E u_i)^*T^{-1}\E u_i\le\E g(y_i)$.
Since $g''(v)=-2q/(1-pv)^3$, we get $\|T^{-1/2}H\|_F^2\le ng(y)$.

The function $j(v)=(1-v)/\sqrt v$ is strictly convex. Thus
\[
 n\sqrt{\rho g(y)}\ge\tr(T^{-1/2}HB^*)=\tr j(T)/p\ge ny/\sqrt t .
\]
Equivalently $y(1-py)\le\rho(1-py/\gamma)(1-y)$.
The quotient of the left side by $(1-py/\gamma)(1-y)$ increases
strictly from zero to infinity on $(0,\min(1,\gamma/p))$.
By \eqref{quadratic} its value is $\rho$ at $y_*=1-M_*$.
This proves the sign of the gap.

Write $\Delta=y_*-y$. The claim is immediate for $\Delta$ bounded
below, by the energy constraint. Otherwise $y,t$ stay in compact
subintervals of $(0,1)$. Put $c=y/(\rho\sqrt t)$, $R=T^{-1/2}H-cB$.
Expanding the square gives
\[
 \|R\|_F^2+\frac{2c}p(\tr j(T)-mj(t))
 \le n\left(g(y)-\frac{y^2}{\rho t}\right)\lesssim n\Delta .
\]
The last bound follows by smoothness and equality at $y_*$.
For $J=j(T)/p$ and $a=j(t)/p$ we obtain
$\|\sqrt J-\sqrt a I\|_F^2\lesssim n\Delta$. Indeed
\[
 (\sqrt{j(v)}-\sqrt{j(t)})^2
 \lesssim j(v)-j(t)-j'(t)(v-t)
\]
on $0<v\le1$. The ratio tends to one at zero, is bounded near $t$
by Taylor's formula and is bounded elsewhere by compactness.

Take orthonormal singular vectors $B^*s_i=\sigma_i v_i$.
Since $J=(cB+R)B^*$,
\[
 d_i=s_i^*Js_i=c\sigma_i^2+\sigma_i s_i^*Rv_i,\qquad
 |\sigma_i-\sqrt{d_i/c}|\le |s_i^*Rv_i|/c .
\]
This follows by rationalization and holds also at zero.
By convexity of $(\sqrt x-\sqrt a)^2$,
$\sum_i(\sqrt{d_i}-\sqrt a)^2\le\|\sqrt J-\sqrt a I\|_F^2$.
Now $a/c=\rho/\gamma$, proving the lemma.
\end{proof}

\section{Resolvents of sampled projections}\label{transport}

We now keep the singular values fixed. As in the analysis of spectral
edges in \cite[Section 2]{Edges}, we vary the spectral parameter to cancel
the leading drift of the resolvent. Here we vary the Bernoulli density
and track two sums of entrywise errors in both directions. For an orthogonal projection $P$
of rank $m$ let $D$ be the diagonal mask of independent bits and put
\[
 Y=P(I+uPDP)^{-1}P,\qquad L=\frac1{np}\E\tr(I+uP_S)^{-1}.
\]
Here $P_S$ is the principal submatrix. Write $e$ for the solution of
\[
 H(e)=\gamma,\qquad H(x)=qx+\frac{p(1+u)x}{1+ux}.
\]
For $u\ge0$ this root is unique in $[0,1]$. Near zero take its analytic
continuation. Substitution in \eqref{quadratic} yields $L_*=(1+ue)^{-1}$.

\subsection{An exact identity}
For an independent uniform index $i$ let $X=(Y_{-i})_{ii}$.
On adding $i$ the diagonal becomes $X/(1+uX)$. Since
$(I+uP_S)^{-1}=I-uY_{SS}$, we have
\[
 L=\E(1+uX)^{-1},\qquad
 \frac1n\E\tr Y=\E\left(qX+\frac{pX}{1+uX}\right)=\gamma-p(1-L).
\]
The last equality follows by taking traces in $Y+uPDY=P$.
Thus $\E H(X)=H(e)$. Subtracting and writing
$X-e=(1+ue)(X-e)/(1+uX)+u(X-e)^2/(1+uX)$ gives
\begin{equation}\label{identity}
 L-L_*=\frac{qu^2}{q(1+ue)^2+p(1+u)}
              \E\frac{(X-e)^2}{1+uX}.
\end{equation}
Only diagonal entries with the corresponding bit absent occur here.
Their fluctuations are generated by the off-diagonal entries when a
new bit is added. We estimate the two quantities together.

\subsection{Varying the sampling density}
Put
\[
 U=\sum_{i\ne j}|Y_{ij}|^4,\qquad
 V=\sum_{i\notin S}|Y_{ii}-e|^2,\qquad
 \E V=nq\,\E|X-e|^2.
\]
We work either with $0\le u\le u_0$, $p\le p_0<1$, or with
$|u|\le1/32$, $p\le1/2$. Constants in this section depend only on
$u_0,p_0$ in the first case and are absolute in the second.

\begin{lemma}\label{flow}
In both ranges,
\[
 \E(U+V)\asymp n E(P),\qquad
 \E V\lesssim\sum_i(P_{ii}-\gamma)^2+p|u|^2 n E(P).
\]
For real $p,u$ bounded away from zero in the first range,
$\E V\gtrsim n E(P)$ as well.
\end{lemma}

\begin{proof}
At density zero only $Y,e,U,V$ are needed.
Vary the density along a curve ending at the prescribed $(p,u)$.
Use $p$ also for the running density, with a prime denoting differentiation
along the curve. Set $\beta=u/(1+ue)$ and solve backwards
\begin{equation}\label{path}
 q u'=\beta(1+u),\qquad q e'=-\beta e(1-e).
\end{equation}
The second equation follows by differentiating $H(e)=\gamma$.
In fact $a=(1+u)e/(1+ue)$ is constant along the curve by \eqref{path}.
Since $\gamma=(1-p)e+pa$, the values at density $0\le s\le p$ are
\begin{equation}\label{explicitpath}
 e_s=\frac{\gamma-sa}{1-s},\qquad
 u_s=\frac{a-\gamma}{(1-a)(\gamma-sa)} .
\end{equation}
For real $u\ge0$, $a<1$ and $\gamma-pa=qe>0$.
In the complex disk the map $x\mapsto\gamma-pux(1-x)/(1+ux)$
is a contraction of $|x|\le2$ into itself, with derivative of modulus
less than $1/4$. Thus $e$ is analytic there and
$\Re((1+u)/(1+ue))>0$. In either range $|u|$ decreases backwards
unless it is zero, so the curve extends to density zero. On the positive
real axis $u$ stays within a constant factor of its terminal value by
the first equation.

For any differentiable function of the mask and the parameters, write
\[
 \mathcal T f=q f'+\sum_{l\notin S}(f_{+l}-f),\qquad
 q(\E f)'=\E\mathcal T f .
\]
In the first expression the derivative holds the mask fixed and is
taken along the real parameter of the curve, also for functions of
complex moduli. The second identity follows by differentiating the
product probabilities. For $l\notin S$, with $\beta_l=u/(1+uY_{ll})$
and $E_{ll}$ the coordinate projection,
\[
 Y_{+l}-Y=-\beta_l YE_{ll}Y,\qquad
 Y(I-D)Y=Y-(1+u)YDY .
\]
As $\partial_uY=-YDY$, the choice of characteristic cancels $YDY$,
leaving
\begin{equation}\label{drift}
 \mathcal T Y=-\beta Y+R,\qquad
 R=Y\sum_{l\notin S}(\beta-\beta_l)E_{ll}Y,\qquad
 \|R\|_F\lesssim |u|^2\sqrt V .
\end{equation}
Indeed $\|Y\|\le1$ for positive $u$ and $\|Y\|\le32/31$ on the disk.
All denominators are bounded away from zero.

Put $A_{ij}=|Y_{ij}|^2$. Both row and column sums are bounded,
so $\|A\|\lesssim1$. Writing $A_0$ for its diagonal part gives
$\|(A^2)_{\mathrm{off}}\|_F\le\|A(A-A_0)+(A-A_0)A_0\|_F\lesssim\sqrt U$.
For $|z|^4$ the remainder after the linear term
$4|z|^2\Re(\bar z h)$ is $O(|z|^2|h|^2+|h|^4)$.
Thus the sum of absolute remainders for $U$ is at most a constant times
\[
 \sum_{i\ne j}\big[A_{ij}(A^2)_{ij}+((A^2)_{ij})^2\big]\lesssim U .
\]
The linear terms from \eqref{drift} are $O(U+\sqrt{UV})$ by
Cauchy--Schwarz and boundedness of the entries. Hence
$|\mathcal T U|\lesssim U+V$.

In $V$ the summand at $i$ disappears when its own bit is added.
Removing that jump from the linear term gives exactly
\[
 \begin{aligned}
 \mathcal T V={}&-V+2\Re\sum_{i\notin S}\overline{(Y_{ii}-e)}
 [-\beta Y_{ii}+R_{ii}+\beta_iY_{ii}^2+\beta e(1-e)]\\
 &+\sum_{\substack{i,l\notin S\\i\ne l}}|\beta_l Y_{il}Y_{li}|^2 .
 \end{aligned}
\]
Apart from $R_{ii}$ the bracket is Lipschitz in $Y_{ii}$ and vanishes
at $e$. The linear sum is therefore $O(V)$. The last sum is
$O(|u|^2 U)$ by $2|Y_{il}Y_{li}|^2\le |Y_{il}|^4+|Y_{li}|^4$.
At density zero, $Y=P$, $e=\gamma$. Integrating
$|\mathcal T(U+V)|\lesssim U+V$ in expectation gives the two-sided
estimate by Gronwall's inequality. Integrating the upper estimate for
$V$ alone gives the second bound.

For positive real $u$ bounded below, the last sum dominates a constant
times the fourth-power sum over inactive pairs. Conditional on the
other bits, adding either endpoint divides $Y_{il}$ by a number at
least one in modulus. The expected restricted sum is therefore at
least $q^2\E U$. With $v=\E V$ we obtain
\[
 qv'\ge -C v+cq^2\E U\ge -C'v+c'n E(P).
\]
Integration to a density bounded below proves the remaining assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mom}]
For tight unit columns $P=\gamma G$, $P_{ii}=\gamma$ and $E(P)=\gamma^4\varepsilon$.
Take $p\le1/2$. On $|u|\le1/32$ the denominator in \eqref{identity}
is bounded away from zero. The square there is algebraic, so its
absolute value gives, by Lemma~\ref{flow},
\[
 |L-L_*|\lesssim |u|^2\E V/n\lesssim p|u|^4\gamma^4\varepsilon .
\]
The normalized resolvent trace on the range has expectation
$1+(p/\gamma)(L-1)$ by equality of the nonzero spectra. Its error
is therefore $O(p^2|u|^4\gamma^3\varepsilon)$, uniformly even as
$\gamma\to0$. Cauchy's estimate on the circle bounds each raw moment
error by $C32^r p^2\gamma^3\varepsilon$. Centering by the binomial
formula replaces $32$ by $33$, and $q^2\ge1/4$. For $p>1/2$ pass to
the complement, which replaces $Z$ by $I-Z$ and reflects the reference
law about $1/2$. At order four the error is exactly
$p^2q^2\gamma^3\varepsilon$ by \cite[(1.1)]{S}. The union of the
standard and Fourier bases has $\gamma=1/2$ and $\varepsilon=1/m$,
so no larger uniform exponent is possible.
\end{proof}

\section{From projections to frames}

\subsection{Comparison with the polar factor}
Put $F_0=\gamma^{-1/2}(FF^*)^{-1/2}F$. Then $F_0^*F_0=P/\gamma$ and
\[
 D(F)=\gamma\|F-F_0\|_F^2/n+E(P).
\]
For unit columns $|P_{ii}-\gamma|\le2\sqrt\gamma\|(F-F_0)_i\|$.
By \eqref{identity} and Lemma~\ref{flow}, the Bernoulli error gap
$\Delta=M_\rho-M_*$ satisfies $\Delta(F_0)\asymp E(P)$ at $u=\rho/\gamma$.
Its upper bound improves to $C\rho^2 E(P)$ as $\rho\downarrow0$.

A first-order perturbation estimate for $\Delta$ would lose a square
root. Instead we use nonnegativity on the entire sphere $\|F\|_F=\sqrt n$.
For a selected matrix $X$ and $R=(I+\rho X^*X)^{-1}$ the real gradient
of $\tr R$ is $-2\rho XR^2$. Its derivative has norm $O(\rho)$
in Frobenius metric. Indeed
\[
 d(XR^2)[J]=JR^2-\rho XR(J^*X+X^*J)R^2
                 -\rho XR^2(J^*X+X^*J)R ,
\]
and $\|XR\|\le1/(2\sqrt\rho)$, $\|XRX^*\|\le1/\rho$.
After averaging and dividing by $np$, the ambient gradient is bounded
by $2\rho/(p\sqrt n)$. The acceleration of a unit speed great circle
is $1/\sqrt n$, so along it $|\Delta''|\le K=C\rho/(np)$.

Taylor's upper bound at displacement $-\Delta'/K$ and Lemma~\ref{sv}
give $|\Delta'|^2\le2K\Delta$. Integrate the derivative of
$\sqrt{\Delta+\eta}$ and let $\eta\downarrow0$. The shorter arc has
length at most $\pi/2$ times the chord, whence
\[
 |\sqrt{\Delta(F)}-\sqrt{\Delta(F_0)}|
 \lesssim \sqrt{\rho/n}\,\|F-F_0\|_F .
\]
This gives $\Delta(F)\lesssim D(F)$, with bound $O(\rho D(F))$ near
zero. Conversely Lemma~\ref{sv} controls the squared chord by
$Cn\Delta(F)$, hence $E(P)\lesssim\Delta(F)$. This proves
\eqref{gap} for $M_\rho$. For $C_\rho$ integrate the error gap against
$d\rho/\rho$ from zero, using just the upper half of the interval for
the lower bound.

\subsection{The smallest gap}
Let $a=\sum_i(P_{ii}-\gamma)^2$. Cauchy--Schwarz gives
\[
 nE(P)\ge a+\frac{[n\gamma(1-\gamma)-a]^2}{n(n-1)}\gtrsim1 .
\]
For the converse choose $\lfloor m/2\rfloor$ distinct frequencies
uniformly from $1,\ldots,\lfloor(n-1)/2\rfloor$ and take both normalized
real sine and cosine rows at each frequency on the cyclic group of order
$n$. Add the constant unit row for odd $m$. The row projection has
constant diagonal $\gamma$. For $i\ne j$, $P_{ij}$ is $2/n$ times
a sample sum of cosines with an additional term of at most $1/n$.
The sum over the whole population is bounded by the geometric series
identity. Hoeffding's inequality for sampling without replacement
\cite[Section 6]{Hoe} gives $\E|P_{ij}|^4=O(n^{-2})$ by integration.
Some choice therefore has $E(P)=O(1/n)$. Scaling the rows by
$\gamma^{-1/2}$ gives unit columns.

\subsection{Fixed sample size}
For $B=\sqrt\rho F$ and $W_J=(I+B_JB_J^*)^{-1}$ let $f(l)$ be the
mean over $|J|=l$ of either $\tr(I-W_J)$ or $-\log\det W_J$.
The first gives $1-M_\rho$ after division by the sample size, the
second gives $C_\rho$. Their expected increments are bounded by
$1$ and $\rho$ respectively, by the rank-one formulas and uniformity
of the next index. We claim
\begin{equation}\label{second}
 |f(l+2)-2f(l+1)+f(l)|\le C(\rho)/(l+1).
\end{equation}

Fix $J$ of size $l+2$ and delete two distinct indices $i,j$.
Write $K=I-B_J^*W_J B_J=(I+B_J^*B_J)^{-1}$ and
$V=B_J^*W_J^2B_J=K-K^2$. For a deletion set $I'$ the decrease
in the two statistics is respectively
$\tr(K_{I'}^{-1}V_{I'})$ and $-\log\det K_{I'}$ by the inverse and
determinant lemmas. Put $d=K_{ii}K_{jj}-|K_{ij}|^2$.
Subtracting the double decrease from the sum of the two single decreases
gives respectively
\[
 \frac{2\Re(K_{ij}V_{ji})-|K_{ij}|^2(V_{ii}/K_{ii}+V_{jj}/K_{jj})}{d},
 \qquad \log\frac{d}{K_{ii}K_{jj}} .
\]
Both absolute values are at most $(3|K_{ij}|^2+|V_{ij}|^2)/d$.
Orient each pair so $K_{ii}\le K_{jj}$. By the Schur complement,
\[
 1/d=(K_{\{i,j\}}^{-1})_{ii}/K_{jj}
 \le (1+\|b_i\|^2)/K_{ii}.
\]
As $K^2,V^2\preceq K$, summing over partners of $i$ costs at most
$4(1+\|b_i\|^2)$. Averaging over $J$ and dividing by $\binom{l+2}2$
proves \eqref{second}.

For $N\sim\operatorname{Bin}(n,k/n)$ subtract
$f(k)+(N-k)(f(k+1)-f(k))$ from $f(N)$. For $N\ge k/2$
the remainder is $O_\rho(((N-k)^2+|N-k|)/k)$ by \eqref{second}.
Otherwise it is $O_\rho(k)$ on an exponentially unlikely event.
Taking expectations and dividing by $k$ proves the fixed-size assertion
of Theorem~\ref{main}.

\section{The first correction for equiangular tight frames}\label{bias}

For an equiangular tight frame (ETF) the fourth powers in $E(P)$ are
fixed by the dimensions. To compute the leading error we need the
phases as well. Write
\[
 P=\gamma G=\gamma I+\sqrt{\frac{\gamma(1-\gamma)}{n-1}}\,Q,
 \qquad W_{ij}=Q_{ij}^2/n .
\]
Thus $Q$ is Hermitian with zero diagonal and unimodular off-diagonal
entries. The square in $W$ is taken without conjugation. Put
\[
 y=1-M_*,\qquad t=\frac{y}{\gamma(1-py)},\qquad
 x=pq\gamma(1-\gamma)t^2 .
\]
By \eqref{quadratic},
$y(1-py)=\rho(1-py/\gamma)(1-y)$.
In particular $y$ increases from zero towards $\min(1,\gamma/p)$,
so $0<x<1$ at finite positive $\rho$.

\begin{theorem}\label{first}
For independent sampling set
\[
 L_n(x)=\frac{x^3}{2(1-x)}-\frac12\log\det(I-xW).
\]
For uniform sampling of $k$ columns subtract $x/[2(1-x)]$ from
this expression. In the respective models,
\[
 np(C_*-C_\rho)=L_n(x)+o(1),\qquad
 np(M_\rho-M_*)=\rho x'(\rho)L_n'(x)+o(1).
\]
The errors tend to zero uniformly over ETFs and on compact subsets
of $0<p,\gamma<1$, $0<\rho<\infty$.
\end{theorem}

For real ETFs $W$ is fixed by $n$. For complex ETFs even the order
of the fixed-size bias can depend on the frame, as we show below.
The subtraction in Theorem~\ref{first} quantifies the difference
between sampling models asked about in \cite[Section 11.2, Question 3]{H}
for these two means. It does not determine the fluctuations studied
in connection with Question 7.

\begin{proof}
\textit{Centering the determinant.}
Let $D$ be the diagonal mask. We claim that
\begin{equation}\label{centered}
 np(C_*-C_\rho)=-\E\log\det(I+t(P-\gamma I)(D-pI)).
\end{equation}
Indeed, put $h=1-py/\gamma$ and $b=py/h$. Extracting $I+bG$
from $I+\rho GD$ leaves $I+hG(\rho D-bI)$ since $G^2=G/\gamma$.
Its diagonal part is $J=(1-py)(I-yD)^{-1}$ and
$h(\rho D-bI)J^{-1}=\gamma t(D-pI)$. The two extracted factors
contribute in expectation, per column,
\[
 -\gamma\log h+\log(1-py)-p\log(1-y)=p C_* .
\]
Both sides vanish at zero and have derivative $py/\rho$ by the
equation for $y$. This proves \eqref{centered} in both models.

\medskip\noindent\textit{Which words contribute?}
We first compare Taylor coefficients at zero. In the logarithm series,
a cyclic word of length $j$ contributes the product of its $Q$ entries,
the expected product of the centered bits at its vertices, and the factor
\[
 \frac{(-1)^j}{j}\left(t\sqrt{\frac{\gamma(1-\gamma)}{n-1}}\right)^j .
\]
Words have a distinguished starting position and no equal neighbors,
including across the closing edge. Since $t(0)=0$, only finitely many
lengths enter any given coefficient.

Fix a pattern of equalities with $v$ vertices, of which $s$ occur once.
For independent bits a singleton kills the expectation. At fixed size,
write $Z_i=D_{ii}-p$. For distinct indices, summing over the first
index gives
\[
 (n-v+1)\E Z_1\prod_{i=2}^v Z_i^{a_i}
 =-\sum_{i=2}^v\E Z_i^{a_i+1}
        \prod_{\substack{2\le l\le v\\l\ne i}} Z_l^{a_l}.
\]
Each step removes at most two singletons, giving $O_j(n^{-\lceil s/2\rceil})$.
Without singletons the expectation differs from its independent value
by $O_j(1/n)$ by coupling draws with and without replacement.
Summing labels costs at most $n^v$. Since $j\ge2v-s$, only $j=2r$
with even $s$ and all multiplicities one or two can contribute in the limit.

If an unoriented edge occurs only once, fix all labels except its
endpoints. The remaining sum is a bilinear form in $Q$ or its transpose
with entries of both vectors bounded by one. Previously used labels are
excluded by zeroing entries, and $Q_{ii}=0$ excludes coincident endpoints.
Thus $\|Q\|=O(\sqrt n)$ saves a factor $n^{-1/2}$.
The remaining connected graph has between $v-1$ and $r=v-s/2$
distinct edges. Write $(n)_j=n(n-1)\cdots(n-j+1)$.

\smallskip\noindent
(i) For $s=2$ the graph is a tree with doubled edges, hence a path
by the degrees. There are $(n)_{r+1}/2$ labeled paths and $2r$
starting positions on each out-and-back walk. At fixed size the
recurrence gives $-(pq)^r/n+O_r(n^{-2})$, since only merging the two
singletons contributes at first order. This gives $-x^r/2$ for each
$r\ge1$, accounting for the entire change of sampling model.

\smallskip\noindent
(ii) For $s=0$ each vertex has degree four counting repetitions.
A leaf forces four traversals of its edge, exhausting the degree of
its neighbor. This gives $n(n-1)$ words at $r=2$, contributing $x^2/4$
in the limit.

\smallskip\noindent
(iii) Otherwise the underlying graph is a cycle of length $r\ge3$
with doubled edges. Conservation of flow allows one traversal each
way or two in the same direction. In the first case each of the
$(n)_r/(2r)$ cycles gives $2r^2$ words with phase one. Indeed, choose
one of $2r$ first arcs. The last exits at the other vertices form a
tree directed toward the start, since exit times strictly increase
along them until reaching the start. Conversely each of the $r$ trees
fixes the order of the two exits at every vertex. Following these orders
uses every arc, since after closing at the start any unused exits would
propagate along the tree back to the exhausted start by balance.
In the second case summing the phases gives $n^r\tr W^r+O_r(n^{r-1})$,
where the error removes repeated labels. Together the contributions are
\[
 \frac{x^r}{2r}(r+\tr W^r)+o(1).
\]
Since $\tr W=0$ and $\tr W^2=1-1/n$, these terms give the asserted
log determinant and rational term coefficient by coefficient.

\medskip\noindent\textit{Extension to positive signal-to-noise ratios.}
Fix compact ranges for $p,\gamma$ in $(0,1)$ and a segment $[0,R]$
of values of $\rho$. On a common complex neighborhood, $y$ is analytic
by \eqref{quadratic} and $|x|$ stays strictly below one. Thus $L_n$
is uniformly bounded there by $\|W\|\le1$ and $|\tr W^j|\le1$ for $j\ge2$.

For independent sampling the upper estimate of Lemma~\ref{flow}
extends to a sufficiently thin complex neighborhood of the real
$u$-segment $[0,R/\min\gamma]$. On this segment $H'(e)\ge q$, so $e$ and
$a$ extend analytically. Both $1-a$ and $\gamma-sa\ge qe$ are
bounded away from zero there, uniformly for $0\le s\le p$.
By \eqref{explicitpath} the complex trajectories thus stay uniformly
close to the real ones. The inverses and scalar denominators remain
bounded away from singularity since $0\le PDP\le I$.
The estimates of absolute values in \eqref{drift} and the two remainder
bounds then apply unchanged. As $nE(P)=O(1)$, \eqref{identity} gives
$n|M_\rho-M_*|=O(|\rho|^2)$. Integration gives a uniform bound for
$np(C_*-C_\rho)$.

At fixed size, \eqref{second} for the log determinant extends to the
same neighborhood after shrinking it. Indeed $K=(I+\rho G_J)^{-1}$
has spectrum bounded away from zero on the real segment and varies
uniformly in norm since $\|G_J\|\le1/\gamma$. The mixed difference
$\log(1-K_{ij}K_{ji}/(K_{ii}K_{jj}))$ is therefore bounded in modulus
by $C(|K_{ij}|^2+|K_{ji}|^2)$, with the logarithm continued from the
real axis. Sum using $\|K\|_F^2=O(|J|)$. The same binomial averaging
argument as before gives an $O(1)$ change in the unnormalized expectation.

By Montel's theorem every sequence of differences $np(C_*-C_\rho)-L_n(x)$
has a locally convergent subsequence. All Taylor coefficients of the
limit vanish at zero, so it vanishes throughout the connected neighborhood.
This proves uniform convergence on compact sets. Cauchy's formula and
$\rho C_\rho'=1-M_\rho$ give the second assertion.
\end{proof}

\subsection{Dependence on the phases}

\begin{proposition}\label{match}
Let $n=42\cdot2^a$ and $p=\gamma=1/2$. In either sampling model
a continuous family of complex ETFs gives a continuum of limiting
coefficients in Theorem~\ref{first} at every $\rho>0$, for both means.
At fixed size, for each mean separately, there is an open interval
of $\rho$ on which, for every sufficiently large $a$, some ETF attains
the MANOVA mean exactly and others lie on either side of it.
The choice of ETF may depend on $a$, $\rho$ and the mean.
\end{proposition}

\begin{proof}
We use a deformation of a Paley conference matrix as in
\cite{ET,FM}, followed by ETF doubling \cite[Theorem 6]{FI}.
Start with the symmetric matrix of order $d=42$ indexed by
$\infty$ and the field of order $41$, with zero diagonal, border ones
and finite entries given by the quadratic character of the difference.
Its square is $41I$ by the quadratic character sum (for distinct shifts the
character correlation is $-1$, by taking the ratio of the two arguments).
Conjugate by the unitary multiplying the difference of the first two
coordinate vectors by $e^{i\theta}$ and fixing its orthogonal complement,
$0\le\theta\le\pi/2$. The internal two-by-two block is unchanged.
The other columns agree or disagree in these rows, twenty of each
by orthogonality, so all off-diagonal moduli stay one.

Starting with this $Q$, iterate
\[
 Q'=\begin{pmatrix}Q&Q+iI\\Q-iI&-Q\end{pmatrix},\qquad
 T'=\begin{pmatrix}T&T-I\\T-I&T\end{pmatrix},\quad T=nW .
\]
Indeed $(Q')^2=(2n-1)I$ and $T'$ is its entrywise square.
Thus $I+Q/\sqrt{n-1}$ is an ETF Gram matrix at every stage.
The eigenvalues of $T'$ are those of $2T-I$ and $n$ copies of one.
Writing $T_0$ for the initial entrywise square, we obtain
\[
 \det(I-xW)\longrightarrow e^{-x}D_\theta(x),\qquad
 D_\theta(x)=\det(I-x(T_0-I)/d).
\]
Here $n-d$ eigenvalues of $W$ equal $1/n$ and the others differ
from those of $(T_0-I)/d$ by $1/n$. This also gives convergence
of derivatives.

The entries of $T_0+I$ are all one except between the first pair and
the disagreeing columns, where they are $e^{2i\theta}$ and its conjugate.
On the three groups of sizes $2,20,20$ this matrix has constant blocks.
With $u=1+2x/d$, reduction to the three group indicators gives
\[
 D_\theta=u^d\left(1-\frac xu+
 1600(1-\cos(2\theta))\left(\frac{x}{du}\right)^3\right).
\]
Indeed the three-by-three phase matrix has zero principal minors
of order two and determinant $-2(1-\cos(2\theta))$.
In either model the change in the limiting capacity coefficient from
$\theta=0$ is
\[
 -\frac12\log\left(1+
 \frac{1600(1-\cos(2\theta))x^3}{d^3u^2(u-x)}\right).
\]
Both this expression and its $x$-derivative decrease strictly with
$\theta$ for $0<x<1$, since $x^3/[u^2(u-x)]$ has positive derivative.
Here $\rho=2\sqrt{x}/(1-\sqrt{x})^2$, so the same ordering holds
for the error coefficient.

At fixed size the limiting capacity coefficient is
$B_\theta(x)=-(x^2+\log D_\theta(x))/2$.
We have $B_0(0)=0$, $B_0'(0)=-1/2$ and $B_0(1)>0$ since
$D_0(1)=(2/d)(1+2/d)^{d-1}<2e^2/d<e^{-1}$.
These signs persist for small positive $\theta$. Fix such an interior
angle. Both $B_\theta$ and $B_\theta'$ have a zero in $(0,1)$, the
latter at a negative minimum of $B_\theta$. At each respective zero
the endpoint angles give opposite signs. By uniform convergence the
same holds for the corresponding finite-size biases on a small closed
interval around that zero for all sufficiently large $a$. Continuity
in the angle proves the assertion.
\end{proof}

\section{Consequences}\label{conseq}

\subsection{One observation determines the limiting law}
Suppose $m/n\to\gamma_0\in(0,1)$ and the frames have full row rank.
In either sampling model the following are equivalent:
\begin{itemize}
\item one gap tends to zero at one limiting density in $(0,1)$ and
one fixed $\rho>0$,
\item $D(F)\to0$,
\item the empirical law of $G_S$ converges in probability to the
mean-one MANOVA law at every limiting density in $(0,1)$,
\item the same convergence holds at one such density.
\end{itemize}
Indeed Theorem~\ref{main} gives both gaps at every fixed $\rho$ from
$D(F)\to0$. The expected resolvent traces determine the limit law.
Changing one bit changes a resolvent trace by at most one by interlacing.
Bounded differences and concentration of the sample size give convergence
in probability, also after conditioning on size $k=np$ at a cost
$O(\sqrt n)$ in probability bounds. Conversely weak convergence at one
density suffices for the bounded MMSE test. For unit columns the first
term of $D$ tends to zero precisely when
$n^{-1}\|FF^*-\gamma^{-1}I\|_1\to0$ in trace norm, by Cauchy--Schwarz
and $(\sqrt x-1)^2\le|x-1|$.

\subsection{Independent identically distributed powers}\label{iid}
Fix $F$ before drawing independent copies $X_i$ of $X\ge0$, with
$\Pr(X>0)>0$ and $\E\log(1+X)<\infty$. Write $X_d=\operatorname{diag}(X_i)$.
We now average over all $n$ coordinates, including any inactive ones.
For bounded powers the limiting mutual information for a complex Haar
isometry follows from Couillet, Hoydis and Debbah
\cite[Theorems 1 and 3]{CHD}, taking one user with channel covariance
$X_d$, $m$ streams and power $1/\gamma$ per stream. We obtain a
finite-dimensional bound for arbitrary frames and characterize near equality.

Define
\[
 h=(1+b/\gamma)^{-1},\qquad Z=\frac{X-b}{1+h(X-b)},\qquad \E Z=0.
\]
This determines $b>0$ uniquely. Indeed, with $x=h/(1-bh)$ the equation
is $\E(1+xX)^{-1}=1-bh$. As $b$ increases from zero to infinity,
$x=(1+b(1/\gamma-1))^{-1}$ decreases from one to zero, so the sides
cross strictly. In particular $b$ varies continuously with $\gamma$.

\begin{theorem}\label{powers}
Under the energy constraint $\|F\|_F^2=n$,
\[
 C_X(F):=\frac1n\E\log\det(I+FX_dF^*)\le
 V_X:=\gamma\log(1+b/\gamma)+\E\log(1+h(X-b)).
\]
For a fixed nonconstant law, full row rank and $\gamma$ in a compact
subinterval of $(0,1)$, the gap $\Delta_X=V_X-C_X(F)$ satisfies
$\Delta_X\gtrsim D(F)$, with $\Delta_X\asymp D(F)$ for bounded $X$.
For the same nonconstant law, bounded or not, $\Delta_X\to0$ if and only if $D(F)\to0$.
\end{theorem}

\begin{proof}
Put $H=F^*(I+bFF^*)^{-1}F-hI$. Factoring out $I+bFF^*$ and then
the diagonal factors $1+h(X_i-b)$ gives
\[
 \Delta_X=
 \underbrace{\gamma\log(1+b/\gamma)-n^{-1}\log\det(I+bFF^*)}_{A}
 -n^{-1}\E\log\det(I+H Z_d).
\]
Here $Z_d=\operatorname{diag}(Z_i)$. The last determinant is positive and has mean one by multiaffinity
and independence of the centered bounded $Z_i$. Thus $\Delta_X\ge A$.
Moreover $A\asymp d:=D(F)-E(P)$ for full row rank. Subtract the tangent
at one from $-\log(1+bu/\gamma)$ and divide by $(\sqrt u-1)^2$.
The ratio has positive finite limits at zero, one and infinity, and the
linear terms cancel on summing over $u=\gamma\lambda_j(FF^*)$.

We identify the reference for $X=\rho\xi$ with $\xi$ Bernoulli of
mean $p$. More generally, scaling the powers by $s>0$ gives
\[
 s\frac{d}{ds}V_{sX}=\E\frac{hsX}{1+h(sX-b)}=bh
\]
with $b,h$ evaluated at $sX$. Indeed the terms from their derivatives
cancel by centering. The crossing equation has strictly negative
derivative of right minus left in $b$, and differentiation under the
expectations is bounded locally in $s$. For Bernoulli powers,
$y=bh$ satisfies $y=p\rho h/(1+h(\rho-b))$.
Thus $w=-y$ solves \eqref{quadratic} at $u=\rho/\gamma$.
Since $0<b<\rho$, integration from zero gives $V_X=pC_*$.

Suppose first that $X$ is bounded and nonconstant. At $F_0$ the last
determinant becomes $\det(I+(P-\gamma I)Y_d)$ with $Y=Z/(\gamma+b)$.
Its negative logarithm is separately convex, since the determinant is
affine in each variable and positive throughout the range corresponding
to nonnegative powers. Split $X$ at a fixed threshold into two events
of positive probability. Replacing each $Y_i$ by its conditional mean
on this partition decreases the expected negative logarithm by Jensen.
Alternatively, randomize each $Y_i$ between the endpoints of its support interval with conditional mean $Y_i$ to increase the expectation. Both replacements act independently.

Each resulting law is centered on two points $-u,v$ with
$0<u<1/(1-\gamma)$ and $0<v<1/\gamma$, by the formula for $Y$.
It is exactly the transformed Bernoulli law with parameters
\[
 b'=\frac{u\gamma}{1-u(1-\gamma)},\qquad
 \rho=b'+\frac{v(\gamma+b')}{1-\gamma v},\qquad p=\frac u{u+v}.
\]
Indeed inversion gives powers zero and $\rho$, and centering fixes $b'$.
The parameters stay in compact interior ranges by continuity.
Since $A(F_0)=0$, Theorem~\ref{main} applied to both Bernoulli gaps
$p(C_*-C_\rho(F_0))$ gives $\Delta_X(F_0)\asymp E(P)$.

The great circle argument above applies to $\Delta_X$ on the whole
energy sphere. For $B=FX_d^{1/2}$ and $R=(I+BB^*)^{-1}$ the gradient
of $\log\det(I+BB^*)$ in $B$ is $2RB$, of Frobenius norm $O(\sqrt n)$.
Its derivative $2RJ-2R(JB^*+BJ^*)RB$ is $O(\|J\|_F)$ in that norm
since $\|RB\|\le1/2$ and $\|B^*RB\|\le1$. Bounded powers therefore
give second derivative $O(1/n)$ for $\Delta_X$ along unit speed arcs.
Consequently
\[
 |\sqrt{\Delta_X(F)}-\sqrt{\Delta_X(F_0)}|
 \lesssim \|F-F_0\|_F/\sqrt n=\sqrt{d/\gamma}.
\]
Together with $d\lesssim\Delta_X(F)$ this proves both estimates.

For unbounded $X$ take the two conditional means $\widetilde Z$ of
$Z$ before passing to the polar factor. The powers
$\widetilde X=b+\widetilde Z/(1-h\widetilde Z)$ are nonnegative with
the same $b$. Their values stay bounded and separated by continuity
since both means are strictly below $1/h$. The preceding estimates
are uniform for this continuous family with fixed masses. Separate
convexity at $F$ gives $\Delta_X(F)\ge\Delta_{\widetilde X}(F)\gtrsim D(F)$.
Conversely $C_X(F)\ge C_{X\wedge L}(F)$ and $V_{X\wedge L}\to V_X$
uniformly on the compact interval. Indeed along any converging sequence
of ratios and $L\to\infty$ the roots converge by strict crossing and
the logarithms by dominated convergence. Apply the bounded result at
fixed large $L$, then let $L\to\infty$.
\end{proof}

\subsection{Mean square error for random powers}
Put $W=(I+FX_dF^*)^{-1}$ and $M_X(F)=1-\gamma+n^{-1}\E\tr W$,
the mean square error per input in the Gaussian model.

\begin{proposition}\label{powererror}
If $FF^*=I/\gamma$, then $M_X(F)\ge1-bh$. Both this bound and
Theorem~\ref{powers} are asymptotically attained by the unit column
Fourier constructions above at interior limiting ratios. For two strictly positive power levels
the error bound can fail even with unit columns.
\end{proposition}

\begin{proof}
Define $f(t)=\E[tX/(1+tX)]$ and $\phi(f(t))=t(1-f(t))$ for $t\ge0$.
Then $\phi$ is increasing and convex. Indeed for $t>0$,
$\phi'(f(t))=\E(1+tX)^{-2}/\E[X(1+tX)^{-2}]$ increases since the
ratio of the weights at a larger $t$ to those at a smaller $t$ decreases
in $X$. Omit site $i$ in $W$ to form $W_{-i}$ and put $t_i=f_i^*W_{-i}f_i$.
Rank-one inversion and independence give, for $y=1-M_X(F)$,
\[
 y=n^{-1}\sum_i\E f(t_i),\qquad
 \phi(y)\le n^{-1}\sum_i\E\phi(f(t_i))
 =n^{-1}\E\tr(WFF^*)=1-y/\gamma .
\]
Equality in the scalar inequality holds at $bh=f(x)$ since
$x(1-bh)=h$. Thus $y\le bh$. For the Fourier frames $D(F)\to0$,
so $C_{sX}(F)$ converges to the reference at every $s>0$ along
convergent interior ratios. Concavity in $s$ squeezes its derivative
at one between secant slopes, yielding $y-bh\to0$.

For the counterexample take $B=[I_4,U]$ and $F_\epsilon=(I+\epsilon H)^{1/2}B$,
where
\[
 U=\frac1{17}\begin{pmatrix}-2&-5&-8&-14\\8&-14&-2&5\\10&8&-11&2\\11&2&10&-8\end{pmatrix},
 \qquad H=\begin{pmatrix}0&102&101&114\\102&0&0&70\\101&0&0&0\\114&70&0&0\end{pmatrix}.
\]
Direct multiplication gives $U^TU=I$ and zero diagonal for $B^THB$,
so the columns are unit for small $\epsilon$. Every four are independent:
the smallest absolute entry and smallest absolute $2\times2$ minor of $U$ are both $2/17$,
and the $3\times3$ minors are complementary entries up to sign.

Take powers $1,A$ with probabilities $1-p,p$, $0<p<1/2$. As $A\to\infty$,
the crossing equation gives $b\to(1+p)/(1-2p)$ and $1-bh\to(2-p)/3$.
Given the set $S$ of high powers, the limiting $W$ is the inverse of
$3I+2\epsilon H$ compressed to the orthogonal complement of
$\operatorname{span}(F_{\epsilon,S})$, extended by zero, by the Schur
complement. Its trace is
\[
 (4-|S|)_+/3-(2\epsilon/9)\tr(H\Pi_S)+O(\epsilon^2),
\]
where $\Pi_S$ is the complementary projection at zero. Indeed the
projection varies smoothly with constant rank, and the expansion is
uniform over the finitely many sets. The linear term vanishes for
$|S|\le1$. Inverting the two-column Gram matrices gives
\[
 L=\sum_{|S|=2}\tr(H\Pi_S)
 =\sum_{i,j}\frac{2U_{ij}(HU)_{ij}}{1-U_{ij}^2}
 =\frac{80524904}{537075}.
\]
Since $\E(|S|-4)_+=O(p^5)$, taking $\epsilon=p^{5/2}$ yields
\[
 \lim_{A\to\infty}\bigl(M_X(F_\epsilon)-(1-bh)\bigr)
 =-Lp^{9/2}/36+O(p^5)<0
\]
for small $p$. Hence some finite $A$ suffices. Orthogonal sums of
copies preserve the strict inequality.
\end{proof}

\subsection{Noise amplification}
Suppose $F$ has full row rank and unit columns, $m/n\to\gamma_0$ and
$k/n\to p_0$ with $0<p_0<\gamma_0<1$. Let $S$ be uniform of size $k$. Put
\[
 d=\E\log(\tr G_S^{-1}/k)-b_{k-1},\qquad
 b_j=\log\frac{m(n-j)}{n(m-j)} .
\]
A singular sample gives infinite loss. We claim $D(F)\lesssim d+1/n$.
Following the projected Welch argument of \cite{JX}, let $L_j$ be the
mean negative log squared distance of a column to the span of $j$ others
sampled without replacement. After projection and normalization the
remaining $n-j$ vectors lie in dimension $m-j$. The mean squared inner
product of distinct vectors is at least $(n-m)/[(m-j)(n-j-1)]$ by
Cauchy--Schwarz on the frame eigenvalues. Adding a vector multiplies the
squared distance by one minus this pair's squared inner product. Thus
$L_{j+1}-L_j\ge b_{j+1}-b_j$ by Jensen. The inverse diagonal consists
of reciprocal squared distances, so $0\le L_j-b_j\le d$ for $j<k$.

For a uniform $j$-subset $T$, Gram--Schmidt now gives
\[\E\log\det G_T\ge\log\left(\gamma^{-j}\binom mj\bigg/\binom nj\right)-jd.\]
Expand $\det(I+\rho G_S)$ in principal minors. Applying Jensen to the
convex log-sum-exp of their log determinants (order $S$ randomly) gives
\[
 k C_\rho(F)\ge
 \log\sum_{j=0}^k(\rho/\gamma)^j\binom kj\binom mj
                  \binom nj^{-1}e^{-jd}.
\]
Without $e^{-jd}$ the right side is an upper bound for every frame by
Jensen for the logarithm and Maclaurin's inequality on the eigenvalues
of $FF^*$, since the sum of all order-$j$ principal minors of $G$
is their $j$th elementary symmetric function. The capacity gap to the
finite optimum is thus at most $d$. Theorem~\ref{main} and its Fourier
construction give the claim at, say, $\rho=1$. The converse fails:
duplicating one column of an asymptotically optimal frame by appending
a copy preserves the limiting law by interlacing but makes the loss infinite.

\subsection{Convex functions}
Assume the ratios tend to interior limits $p_0,\gamma_0$.
For either sampling model and every continuous operator convex function
$\phi$ on $[0,\infty)$,
\begin{equation}\label{convex}
 \liminf\frac{\E\tr\phi(G_S)}{np}\ge\int\phi\,d\mu_{p_0,\gamma_0}.
\end{equation}
Indeed, modulo affine terms the representation in
\cite[Theorem 8.1]{HP} uses a nonnegative multiple of $x^2$ and a
positive mixture of $x/(1+s)-x/(x+s)$, $s>0$. The quadratic follows
by expanding the trace and using $\tr G^2\ge n/\gamma$ and
$\sum G_{ii}^2\ge n$. The kernels are resolvents modulo affine terms.
Subtract their tangents at one before applying Tonelli and Fatou.
The Bernoulli comparison even holds at finite $n$ against the current law.

\begin{proposition}\label{allconvex}
If $E(P)\to0$, then \eqref{convex} holds for every continuous convex
$\phi$, with no bound on $\|F\|$.
\end{proposition}

\begin{proof}
Let $J_S$ denote coordinate inclusion. For every continuous $h$ on a
common compact interval containing the spectra of $P_S/\gamma$,
\begin{equation}\label{matrix}
 P\E[J_S h(P_S/\gamma)J_S^*]P=c_h P+o_F(\sqrt n),
\end{equation}
where $c_h$ is the trace of the left side divided by $m$, and the
error is in Frobenius norm. To see this first take independent bits.
By \eqref{drift}, $q(\E Y)'=-\beta\E Y+\E R$ along the characteristic,
with initial value $P$ and $\|\E R\|_F=o(\sqrt n)$ uniformly by
Lemma~\ref{flow}. Thus $\E Y$ is within $o(\sqrt n)$ of a scalar
multiple of $P$. For $h(x)=(1+\rho x)^{-1}$ the left side of
\eqref{matrix} equals $(P-\E Y)/u$ with $u=\rho/\gamma$.
For fixed size use the same random permutation stopped at $k$ and
at an independent binomial count $N$ of mean $k$. The two resolvents
differ by a contraction of rank at most $|N-k|$, with expected
Frobenius norm $O(n^{1/4})$. Constants and these kernels span a dense
subspace by partial fractions, continuity in $\rho$ and Stone--Weierstrass.

Fix $L>0$ and clip $G$ at $L$ by spectral calculus to obtain $G_L$.
For a smooth decreasing convex function $\phi$, the trace tangent
inequality at $P_S/\gamma$ gives
\[
 \E\tr\big[\phi((G_L)_S)-\phi(P_S/\gamma)\big]
 \ge c_{\phi'}(\tr G_L-n)+o(n)\ge o(n).
\]
Indeed the tangent inequality follows by scalar convexity in eigenbases,
and \eqref{matrix} applies since $PG_LP=G_L$ and
$\|G_L-P/\gamma\|_F=O_L(\sqrt n)$. The sign uses $c_{\phi'}\le0$.
Approximate $(v-x)_+$ uniformly on the relevant interval by such functions.
Removing the cutoff costs at most $vn/L$ by interlacing. The reference
matrices $P_S/\gamma$ converge in empirical law by Theorem~\ref{main}
applied to $F_0$ above. Send $n$ and then $L$ to infinity. Affine
functions give equality, so finite maxima of affine functions follow
by decomposing into hinges. Increasing approximation by supporting
lines gives the result for general $\phi$.
\end{proof}

\subsection{A consequence for statistical restricted isometry}
Jiang \cite{JR} determined the threshold for unit norm tight frames
and extended the obstruction below it to frames with trace norm defect
$o(n)$. Some nontight frames can beat this threshold \cite{JN}.
Here we recover the same threshold under a condition on the row space
alone, allowing arbitrary singular values consistent with unit columns.

Suppose $F$ has full row rank and unit columns, $m/n\to\gamma_0$ and
$k/n\to p_0$ with $0<p_0<\gamma_0<1$.
At the limiting ratios put $l=b_-/\gamma_0$ and $h=b_+/\gamma_0$,
replacing $h$ by $1/\gamma_0$ if $p_0+\gamma_0>1$.
Within the class $E(P)\to0$ the optimal distortion threshold for
uniform samples is $\max(1-l,h-1)$. Below it the success probability
$\Pr\{\|G_S-I\|\le\delta\}$ is exponentially small for every such
sequence. Above it some real sequence has exponentially small failure
probability.

Indeed below threshold one of the hinges at $1\pm\delta$ detecting a
violation has positive limiting reference integral. Its trace has
expectation of order $n$ by Proposition~\ref{allconvex}. Adding one
column changes a decreasing hinge trace by a bounded amount by
interlacing, and the same follows for an increasing hinge since
$\tr G_S=|S|$. Bounded differences and conditioning give the claim.

For attainment take a real Haar projection. For $p_0+\gamma_0<1$,
the Gaussian width of unit vectors with squared mass at least $t>b_+$
on a fixed sample is at most
\[
 \sqrt n\big(\sqrt{p_0t}+\sqrt{(1-p_0)(1-t)}+o(1)\big).
\]
Indeed maximize the sum of the two Gaussian block norms weighted by
the two lengths, using concentration and $t>p_0$. The coefficient is
less than $\sqrt{1-\gamma_0}$. Gordon's escape theorem \cite{G}
therefore bounds the largest compressed eigenvalue by $t$ except
with exponentially small probability. Otherwise use the bound one.
Applying the upper bound to $I-P$ gives the lower edge since $p_0<\gamma_0$.
By Markov's inequality typical projections retain exponentially small
conditional failure probability over samples, allowing a fixed margin.
Also $\max_{ij}|(P-\gamma I)_{ij}|=o(1)$ with high probability by
chi-square concentration on coordinate vectors and their pairwise sums
and differences. Choose both properties simultaneously. Normalizing the
columns of a frame with Gram $P/\gamma$ changes the Gram and its range
projection by $o(1)$ in operator norm, the latter by the formula for
the row projection. Hence $E(P)$ for the new projection tends to zero
by summing squares first, and the original margins suffice.

\section{Binary frames}

Haikin et al.\ \cite[Section 11.2, question 19]{H} ask how closely
binary frames can approximate ETF performance. For both regularized
criteria one can attain the asymptotic optimum at all interior limiting ratios.
Use the largest prime $N\le n$, so $n-N=O(n^{0.525})$ by \cite{BHP}.
Let $a$ be the Legendre symbol modulo $N$ with $a(0)=1$. Take
\[
 F_{ij}=m^{-1/2}a(i-j),\qquad 0\le i<m,\quad 0\le j<N,
\]
and append the first $n-N$ columns multiplied entrywise by $a(i)$.
Legendre shifts and their products have been used for bipolar
measurement matrices \cite{Leg}. Here the two gaps in Theorem~\ref{main}
are $O(n^{-0.475})$ in absolute value.

Indeed let $B$ be the first block with the symbol at zero restored
to zero. Quadratic character orthogonality gives
$BB^*=(NI-\mathbf1\mathbf1^*)/m$. Its least eigenvalue is bounded
away from zero. Restoring the ones adds $[I_m,0]/\sqrt m$, so the
first block has full row rank for large $n$. Both the matrix and
the appended block have bounded operator norm. Consequently
\[
 \|FF^*-\gamma^{-1}I\|_F^2=O(1+n-N),
\]
since the appended contribution has rank at most $n-N$ and changing
the scalar from $N/m$ to $n/m$ costs $(n-N)^2/m$ in squared norm.
All off-diagonal entries of $G$ are $O(N^{-1/2}\log N)$ by the
Legendre correlation bounds of Mauduit and S\'ark\"ozy \cite{MS}.
Indeed after cancelling pairs of identical factors every sum involves
one to three distinct shifts. Split the interval at modular wrap points
and omit the at most three zeros before applying the incomplete sum bounds.
Thus $\sum_{i\ne j}|G_{ij}|^4=O(\log^2 n)$ since $\tr G^2=O(n)$.
Now $\|P-\gamma G\|_F^2=\|\gamma FF^*-I\|_F^2$ and the entries are
bounded. This gives $D(F)=O((1+n-N+\log^2 n)/n)$ as required.

Both matrix products use circular convolutions and take $O(n\log n)$
arithmetic operations by FFT. At fixed $\rho$ the condition number
of $I+\rho G_S$ is uniformly bounded, so the conjugate gradient method started at zero
requires $O(\log(2/\eta))$ iterations for relative energy norm error
$\eta$ in exact arithmetic. The support is assumed known.


\begin{thebibliography}{99}
\bibitem{BHP} R. C. Baker, G. Harman and J. Pintz,
\href{https://doi.org/10.1112/plms/83.3.532}{The difference between consecutive primes, II},
Proc. London Math. Soc. \textbf{83} (2001), 532--562.

\bibitem{Edges} L. Blanchi,
\href{https://hexagonmath.org/2612.06537}{Logarithmic incoherence bounds for MANOVA edges and random paving}, Hexagon 2612.06537 (2026).

\bibitem{CHD} R. Couillet, J. Hoydis and M. Debbah,
\href{https://arxiv.org/abs/1011.3717}{Random beamforming over quasi-static and fading channels: A deterministic equivalent approach}, arXiv:1011.3717.

\bibitem{ET} B. Et-Taoui,
\href{https://arxiv.org/abs/1409.5720}{Complex conference matrices, complex Hadamard matrices and equiangular tight frames}, arXiv:1409.5720.

\bibitem{FI} K. Fallon and J. W. Iverson,
\href{https://arxiv.org/abs/2312.09975}{On the optimal arrangement of $2d$ lines in $\mathbb C^d$}, arXiv:2312.09975.

\bibitem{G} Y. Gordon, On Milman's inequality and random subspaces which escape through a mesh in $\mathbb R^n$, in \emph{Geometric Aspects of Functional Analysis}, Lecture Notes in Math. 1317 (1988), 84--106.

\bibitem{H} M. Haikin, M. Gavish, D. G. Mixon and R. Zamir,
\href{https://arxiv.org/abs/2108.12618}{Asymptotic frame theory for analog coding}, arXiv:2108.12618.

\bibitem{HZ} M. Haikin, R. Zamir and M. Gavish,
\href{https://arxiv.org/abs/1801.04548}{Frame moments and Welch bound with erasures}, arXiv:1801.04548.

\bibitem{HZG} M. Haikin, R. Zamir and M. Gavish,
\href{https://arxiv.org/abs/1701.01211}{Random subsets of structured deterministic frames have MANOVA spectra}, arXiv:1701.01211.

\bibitem{HP} F. Hiai, M. Mosonyi, D. Petz and C. B\'eny,
\href{https://arxiv.org/abs/1008.2529}{Quantum $f$-divergences and error correction}, arXiv:1008.2529.

\bibitem{Hoe} W. Hoeffding, Probability inequalities for sums of bounded random variables,
J. Amer. Statist. Assoc. \textbf{58} (1963), 13--30.

\bibitem{JR} K. Jiang,
\href{https://github.com/LabmemJiang/statistical-rip/blob/895849e7438d9be33fd1605c24ebf8d0beb907f0/main.tex}{The statistical restricted isometry threshold for unit norm tight frames}, preprint, 2026.

\bibitem{JN} K. Jiang,
\href{https://github.com/LabmemJiang/nontight-statistical-rip/blob/2d022da4732cae3c72febec3e6c02ac5c762611d/main.tex}{Nontight frames can outperform all tight frames for statistical restricted isometry}, preprint, 2026.

\bibitem{JX} K. Jiang and C. Xu, \href{https://github.com/LabmemJiang/sampled-frame-edges/blob/f3f64cd78e1f41d63525010066ccd766641910ac/main.tex}{Spectral edges of sampled projections and optimal frame performance}, preprint, 2026.

\bibitem{FM} K. Jiang and C. Xu,
\href{https://github.com/LabmemJiang/finite-etf-moments/blob/e5ee0251bd314a5498ccaaeb9580013ae94439fd/main.tex}{The first construction-dependent moments of random subframes of equiangular tight frames}, preprint, 2026.

\bibitem{K} D. Kunisky, \href{https://arxiv.org/abs/2301.09543}{Generic MANOVA limit theorems for products of projections}, arXiv:2301.09543.

\bibitem{MS} C. Mauduit and A. S\'ark\"ozy,
\href{https://doi.org/10.4064/aa-82-4-365-377}{On finite pseudorandom binary sequences I: Measure of pseudorandomness, the Legendre symbol}, Acta Arith. \textbf{82} (1997), 365--377.

\bibitem{S} Y. Shmalo, \href{https://doi.org/10.5281/zenodo.25690616}{Which tight frames have random subframes with the MANOVA spectrum}, preprint, 26 December 2026, \href{https://github.com/yspennstate/random-subframes-and-the-manova-law/blob/10f37fb9b4caf2d7e7df0d2514793dda139a739e/random-subframes-and-the-manova-law.pdf}{archived text}.

\bibitem{SW} Y. Shmalo, \href{https://doi.org/10.5281/zenodo.25690762}{Sharp erasure Welch bounds of orders five and six}, preprint, 2026.

\bibitem{Leg} G. Zhang, R. Mathar and Q. Zhou, \href{https://doi.org/10.1049/el.2016.0765}{Deterministic bipolar measurement matrices with flexible sizes from Legendre sequence}, Electron. Lett. \textbf{52} (2016), 928--930.
\end{thebibliography}
\end{document}